\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Multiple gamma functions, Pick functions and Bernstein functions}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Multiple gamma functions and Pick functions]{Multiple gamma functions, Pick functions and Bernstein functions}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $G_1=\Gamma$, let $G_2$ be the Barnes $G$-function, and let $G_n$ be the multiple gamma function of order $n$, so that
$G_n(z+1)=G_{n-1}(z)G_n(z)$. Das and Swaminathan conjectured that $\log G_n(z+1)/(z^n\operatorname{Log}z)$ is a Pick
function for every $n$, and asked whether it is a Bernstein function. The conjecture is true for $n\le2$, by results of
Berg and Pedersen, and false for $n=3$, as Das, Pedersen and Swaminathan found. We determine all real monic polynomials $Q$
of degree $n$ for which $\log G_n(z+1)/(Q(z)\operatorname{Log}z)$ is a Pick function: the zeros of $Q$ have to be numbers
$c_1,\dots,c_n$ with $c_1=0\le c_2\le2\le c_3\le3\le\dots\le c_n\le n$. So the conjecture is false for all $n\ge3$. Exactly one
of these quotients is a Bernstein function. It belongs to $Q(z)=z(z-2)(z-3)\cdots(z-n)$, and it is even a complete Bernstein
function, with an explicit density.
\end{abstract}

\maketitle

\section{Introduction}

The multiple gamma functions $G_n$ begin with $G_0(z)=z$ and $G_1=\Gamma$. For $n\ge1$, $G_n$ is the only meromorphic
function in $\CC$ with
\begin{equation}\label{eq:def}
  G_n(z+1)=G_{n-1}(z)G_n(z),\qquad G_n(1)=1,\qquad\frac{d^{n+1}}{dx^{n+1}}\log G_n(x)\ge0\quad(x\ge1),
\end{equation}
see Vign\'eras \cite{Vi} and \cite[Lemma 2.1]{DS}. The function $G_2$ is the $G$-function of Barnes. Some values:

\begin{center}
\begin{tabular}{ccccccc}
\toprule
$m$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$\\
\midrule
$G_1(m)$ & $1$ & $1$ & $2$ & $6$ & $24$ & $120$\\
$G_2(m)$ & $1$ & $1$ & $1$ & $2$ & $12$ & $288$\\
$G_3(m)$ & $1$ & $1$ & $1$ & $1$ & $2$ & $24$\\
\bottomrule
\end{tabular}
\end{center}

\medskip
Let $\Log$ be the principal logarithm, and let $\log G_n(z+1)$ be the branch that is real for $z>-1$. Let $\HH$ be the upper
half plane. We consider functions that are real on $(0,\infty)$ and holomorphic in $\CC\setminus(-\infty,0]$, except for poles
on $(0,\infty)$. Such a function $f$ is called a \emph{Pick function} if $\im f\ge0$ in $\HH$. A function
$f\colon(0,\infty)\to[0,\infty)$ is a \emph{Bernstein function} if $(-1)^{k-1}f^{(k)}\ge0$ for all $k\ge1$, and a
\emph{complete Bernstein function} if $f(x)=a+bx+\int_0^\infty\frac x{t+x}\,d\sigma(t)$ with $a,b\ge0$ and a positive measure
$\sigma$. Every complete Bernstein function is a Bernstein function and a Pick function.

Berg and Pedersen \cite{BP1,BP2} proved that $\log\Gamma(z+1)/(z\Log z)$ is a Pick function and a Bernstein function, and
Pedersen \cite{Pe1} proved that $\log G_2(z+1)/(z^2\Log z)$ is a Pick function. Das and Swaminathan \cite{DS} conjectured
that
\[
  f_n(z)=\frac{\log G_n(z+1)}{z^n\Log z}
\]
is a Pick function for every $n\ge1$, with an explicit integral formula, and asked whether it is a Bernstein function. For
$n=3$, however, this is false because of the behavior near $0$. This was noticed by Das, Pedersen and Swaminathan \cite{DPS},
who showed that $(\log G_3(z+1)-G_3'(1)z)/(z^3\Log z)+G_3'(1)/(z-1)$ is a Pick function. They remark that a similar
modification is needed for larger $n$.

We change the denominator instead. In the table, the row of $G_n$ begins with $n+1$ ones, and this is so for all $n$ by
\eqref{eq:def}. So $\log G_n(z+1)$ vanishes for $z=0,1,\dots,n$. One of these numbers, $1$, is also a zero of $\Log z$. This
suggests dividing by $z(z-2)(z-3)\cdots(z-n)$ and not by $z^n$. For $t\ge1$ let $N_n(t)=\binom{\lfloor t\rfloor+n-1}n$, and
let $N_n(t)=0$ for $t<1$.

\begin{theorem}\label{thm:formula}
For $n\ge0$ and $z\in\CC\setminus(-\infty,-1]$ we have
\[
  \log G_n(1+z)=z(z-1)\cdots(z-n)\int_1^\infty\frac{N_n(t)}{t(t+1)\cdots(t+n)}\,\frac{dt}{t+z}.
\]
\end{theorem}

\begin{theorem}\label{thm:main}
Let $n\ge1$ and
\[
  F_n(z)=\frac{\log G_n(z+1)}{z(z-2)(z-3)\cdots(z-n)\Log z},\qquad
  r_n(t)=\frac{N_n(t)\log t+(-1)^{n-1}\log|G_n(1-t)|}{t(t+2)(t+3)\cdots(t+n)(\log^2t+\pi^2)}.
\]
Then $r_n(t)>0$ for all $t>0$ that are not integers, $\int_0^\infty r_n(t)\,dt/t=1/n!$, and
\[
  F_n(z)=\int_0^\infty\frac z{t+z}\,\frac{r_n(t)}t\,dt\qquad(z\in\CC\setminus(-\infty,0]).
\]
So $F_n$ is a complete Bernstein function and a Pick function. It increases from $0$ to $1/n!$ on $(0,\infty)$.
\end{theorem}

For $n=1$ the products in the denominators are $z\Log z$ and $t(\log^2t+\pi^2)$, and this is the theorem of Berg and
Pedersen. The next theorem describes all denominators of the same kind that are possible.

\begin{theorem}\label{thm:all}
Let $n\ge1$, let $Q$ be a monic polynomial of degree $n$ with real coefficients, and let
$f_Q(z)=\log G_n(z+1)/(Q(z)\Log z)$.
\begin{enumerate}
\item[(a)] $f_Q$ is a Pick function if and only if $Q$ has real zeros $c_1\le c_2\le\dots\le c_n$ with
\[
  c_1=0,\qquad0\le c_2\le2,\qquad i-1\le c_i\le i\quad(3\le i\le n).
\]
\item[(b)] $f_Q$ is a Bernstein function if and only if $Q(z)=z(z-2)(z-3)\cdots(z-n)$.
\end{enumerate}
\end{theorem}

For $Q(z)=z^n$ the condition in (a) is true for $n\le2$ and false for $n\ge3$. So $f_n$ is a Pick function exactly for
$n\le2$, and it is a Bernstein function exactly for $n=1$. This answers both questions of \cite{DS}. For $n=2$ the
polynomials in (a) are $z(z-c)$ with $0\le c\le2$, and $c=0$ is the theorem of Pedersen.

The proof of Theorem~\ref{thm:main} uses the contour integral of Berg and Pedersen \cite{BP3}. The formula of
Theorem~\ref{thm:formula} replaces their estimates of the gamma function, and it makes the sign of $r_n$ visible.

\section{Proof of Theorem~\ref{thm:formula}}\label{sec:formula}

Let $q_n(t)=N_n(t)/(t(t+1)\cdots(t+n))$ and, for $z\in\CC\setminus(-\infty,-1]$,
\[
  S_n(z)=\int_1^\infty\frac{q_n(t)}{t+z}\,dt,\qquad H_n(z)=z(z-1)\cdots(z-n)\,S_n(z).
\]
As $N_n(t)\le t(t+1)\cdots(t+n-1)/n!$, we have $0\le q_n(t)\le1/(n!\,t)$, and the integral converges. We have
$H_0(z)=\int_1^\infty(\frac1t-\frac1{t+z})\,dt=\Log(1+z)=\log G_0(1+z)$. Let $n\ge1$. We show first that
\begin{equation}\label{eq:H}
  H_n(z+1)-H_n(z)=H_{n-1}(z).
\end{equation}
We divide this by $z(z-1)\cdots(z-n+1)$. Then the claim is $(z+1)S_n(z+1)-(z-n)S_n(z)=S_{n-1}(z)$. As $q_n=0$ on $(0,1)$, we have
$S_n(z+1)=\int_1^\infty q_n(t-1)/(t+z)\,dt$. We write $z+1=(t+z)-(t-1)$ and $z-n=(t+z)-(t+n)$ under the integrals. The left side
is
\[
  \int_1^\infty\bigl(q_n(t-1)-q_n(t)\bigr)\,dt+\int_1^\infty\frac{(t+n)q_n(t)-(t-1)q_n(t-1)}{t+z}\,dt.
\]
The first integral is the limit of $-\int_{T-1}^Tq_n(t)\,dt$ for $T\to\infty$, which is $0$. In the second one,
\[
  (t+n)q_n(t)-(t-1)q_n(t-1)=\frac{N_n(t)-N_n(t-1)}{t(t+1)\cdots(t+n-1)}=q_{n-1}(t),
\]
because $N_n(t)-N_n(t-1)=N_{n-1}(t)$ by Pascal's rule. This proves \eqref{eq:H}.

Now assume that $\exp H_{n-1}(z)=G_{n-1}(1+z)$, and let $g(z)=\exp H_n(z-1)$. By \eqref{eq:H}, $g(z+1)=G_{n-1}(z)g(z)$. This equation
also continues $g$ to a meromorphic function in $\CC$. We have $g(1)=1$ because $H_n(0)=0$. For fixed $t$ the polynomial
$z(z-1)\cdots(z-n)$ has the value $(-1)^{n+1}t(t+1)\cdots(t+n)$ at $z=-t$. So
\[
  \frac{z(z-1)\cdots(z-n)}{t(t+1)\cdots(t+n)}\cdot\frac1{t+z}=\frac{(-1)^{n+1}}{t+z}+\text{a polynomial in $z$ of degree $n$},
\]
and $H_n^{(n+1)}(x)=(n+1)!\int_1^\infty N_n(t)(t+x)^{-n-2}\,dt>0$ for $x>-1$. Hence $g$ has the properties \eqref{eq:def}, and
$g=G_n$.\qed

\section{The sign of the density}\label{sec:sign}

Let $t>0$ be not an integer, and let $z\to-t$ in $\HH$. Then $S_n(z)$ tends to a real number minus $i\pi q_n(t)$, and
$z(z-1)\cdots(z-n)$ tends to $(-1)^{n+1}t(t+1)\cdots(t+n)$. Since $\exp H_n(z)=G_n(1+z)$, we get
\begin{equation}\label{eq:boundary}
  \log G_n(1+z)\to\log|G_n(1-t)|+(-1)^ni\pi N_n(t)\qquad(z\to-t,\ z\in\HH).
\end{equation}
Let $E_n(t)=N_n(t)\log t+(-1)^{n-1}\log|G_n(1-t)|$ be the numerator of $r_n(t)$.

\begin{lemma}\label{lem:sign}
We have $E_n(t)>0$ for all $n\ge1$ and all $t>0$ that are not integers.
\end{lemma}

\begin{proof}
For $0<t<1$ we have $N_n(t)=0$, and Theorem~\ref{thm:formula} with $z=-t$ gives
$E_n(t)=t(t+1)\cdots(t+n)\int_1^\infty q_n(u)/(u-t)\,du>0$. Let $t>1$. Then $E_0(t)=\log t-\log(t-1)>0$. For $n\ge1$ we have
$G_n(2-t)=G_{n-1}(1-t)G_n(1-t)$, so
\[
  (-1)^{n-1}\log|G_n(1-t)|=(-1)^{n-1}\log|G_n(1-(t-1))|+(-1)^{n-2}\log|G_{n-1}(1-t)|.
\]
Together with $N_n(t)=N_n(t-1)+N_{n-1}(t)$ this gives
\[
  E_n(t)=E_n(t-1)+E_{n-1}(t)+N_n(t-1)\log\frac t{t-1}.
\]
The claim follows by induction on $n$ and, for fixed $n$, on $\lfloor t\rfloor$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

Let $n\ge1$. By Theorem~\ref{thm:formula},
\begin{equation}\label{eq:F}
  F_n(z)=\frac{z-1}{\Log z}\,S_n(z).
\end{equation}
This is holomorphic in $\CC\setminus(-\infty,0]$, because $\Log$ has only one zero there, a simple one at $1$. If $z\to-t$ in
$\HH$, then $z(z-2)\cdots(z-n)\to(-1)^nt(t+2)\cdots(t+n)$ and $\Log z\to\log t+i\pi$. With \eqref{eq:boundary} we get for all
$t>0$ that are not integers
\begin{equation}\label{eq:jump}
  \im F_n(z)\to\pi\,r_n(t)\qquad(z\to-t,\ z\in\HH).
\end{equation}
In the following $C$ stands for constants that depend only on $n$.

\emph{Large circles.} Let $r=k+\frac12$ with an integer $k\ge1$, and let $|z|=r$ and $\im z\ge0$, where for $z=-r$ we take the
limit from $\HH$. For $k<t<k+1$ the function $q_n(t)$ is a rational function of $t$ without poles near this interval. The point
$w=-z$ is in the closed lower half plane. So in $S_n(z)$ we may replace the segment $|t-r|\le\frac14$ of the path of
integration by the half circle above it. On the half circle $|q_n(t)|\le C/r$ and $|t-w|\ge\frac1{10}$. The second inequality is
clear if $|w-r|\le\frac18$ or $|w-r|\ge1$. Otherwise it follows from $|t-w|\ge|\im w|$, because $|w|=r$ gives
$r-\re w=|w-r|^2/(2r)\le\frac13|w-r|$. On the rest of the path $|t+z|\ge|t-r|\ge\frac14$. So
\[
  |S_n(z)|\le\frac Cr+\int_{t\ge1,\,|t-r|\ge1/4}\frac{dt}{t\,|t-r|}\le\frac{C\log r}r,
\]
and \eqref{eq:F} gives $|F_n(z)|\le C$ on all these circles, since $|\Log z|\ge\log r$ and $F_n(\bar z)=\overline{F_n(z)}$.

\emph{Limits.} Let $z=\varrho e^{iv}$ with a fixed $v\in(-\pi,\pi)$ and $\varrho\to\infty$. As $q_n(t)=1/(n!\,t)+O(t^{-2})$ and
$|t+z|\ge(t+\varrho)\cos(v/2)$, we have $S_n(z)=\Log(1+z)/(n!\,z)+O(1/\varrho)$ and $F_n(z)\to1/n!$. For $z\to0$ the function $S_n$
stays bounded, and $F_n(z)\to0$. Near $-j$ with $j=1,2,\dots$ we have $F_n(z)=O(1+|\log|z+j||)$, and at all other points of
$(-\infty,0)$ the function $F_n$ has continuous extensions from both sides.

\emph{The contour integral.} We apply Cauchy's formula to $F_n$ on the circle of radius $r=k+\frac12$, cut along the negative
axis, with a small circle around $0$. For $k\to\infty$ the contribution of the large circle tends to $1/n!$ by dominated
convergence, and the contribution of the small circle tends to $0$ with its radius. By \eqref{eq:jump} the two sides of the cut
contribute $-\int_0^rr_n(t)/(t+z)\,dt$. So for all $z\in\CC\setminus(-\infty,0]$
\[
  F_n(z)=\frac1{n!}-\lim_{k\to\infty}\int_0^{k+1/2}\frac{r_n(t)}{t+z}\,dt=\frac1{n!}-\int_0^\infty\frac{r_n(t)}{t+z}\,dt,
\]
where the last integral converges because $r_n>0$ by Lemma~\ref{lem:sign} and the limit exists for $z=1$. For $z\to0$ on the
positive axis we get $\int_0^\infty r_n(t)\,dt/t=1/n!$, and $\frac1t-\frac1{t+z}=\frac z{t(t+z)}$ gives the formula of the
theorem. The rest is clear, because $\im\frac z{t+z}=t\im z/|t+z|^2>0$ in $\HH$.\qed

\medskip
\emph{Remark.} For $a>1$ the same proof shows that $F_n(z)\Log z/\Log(az)$ is a Pick function, as in \cite{BP3} for $n=1$. In the density,
$E_n(t)$ is replaced by $E_n(t)+N_n(t)\log a$ and $\log^2t$ by $\log^2(at)$. The simple pole at $\frac1a$ contributes
$\frac1a(\frac1a-1)S_n(\frac1a)/(z-\frac1a)$, which is a Pick function, too.

\section{Proof of Theorem~\ref{thm:all}}\label{sec:all}

Let $P(z)=z(z-2)(z-3)\cdots(z-n)$ and $R=P/Q$. Then $f_Q=F_nR$, and $R$ tends to $1$ at infinity. By Theorem~\ref{thm:main} we
have $F_n(z)=\int_0^\infty\frac z{t+z}\,d\sigma(t)$ with a finite positive measure $\sigma$. So $F_n>0$ on $(0,\infty)$ and
$\im F_n>0$ in $\HH$.

\emph{Step 1.} We show that $f_Q$ is a Pick function if and only if
\begin{equation}\label{eq:R}
  R(z)=1-\sum_i\frac{A_i}{z-c_i}\quad\text{with finitely many different $c_i\ge0$ and $A_i>0$.}
\end{equation}
If \eqref{eq:R} holds, then $f_Q$ is the sum of $F_n$ and the functions $-A_iF_n(z)/(z-c_i)$. For $c\ge0$ we have
\[
  -\frac1{z-c}\cdot\frac z{t+z}=-\frac1{t+c}\Bigl(\frac t{t+z}+\frac c{z-c}\Bigr),
\]
and $-1/(t+z)$ and $-1/(z-c)$ are Pick functions. So $f_Q$ is a Pick function.

Let $f_Q$ be a Pick function. As $F_n$ has no zeros in $\HH$, all poles of $R$ are real. By the lemma of Schwarz and Pick, the
hyperbolic distance of $f_Q(x+iy)$ and $f_Q(x+i)$ is at most $\log(1/y)$ for real $x$ and $0<y<1$. So
\begin{equation}\label{eq:growth}
  y\,|f_Q(x+iy)|\ \text{ is bounded for $0<y<1$, for every fixed real $x$.}
\end{equation}
Let $c>0$ be a pole of $R$. As $F_n(c)>0$, it is a pole of $f_Q$ of the same order. By \eqref{eq:growth} it is simple, and $\im
f_Q\ge0$ in $\HH$ shows that its residue is negative. So $R$ has a negative residue at $c$, too. By \eqref{eq:jump}, $\im
f_Q(z)\to\pi r_n(t)R(-t)$ for $z\to-t$ in $\HH$, if $t>0$ is not an integer and $-t$ is not a pole of $R$. So $R\ge0$ on
$(-\infty,0)$. A pole $-t_0<0$ of $R$ would therefore have an even order. This contradicts \eqref{eq:growth}, because
$|F_n(-t_0+iy)|$ does not tend to $0$ for $y\to0$: its limit is at least $\pi r_n(t_0)$ if $t_0$ is not an integer, and
otherwise it is infinite, because $q_n$ has a jump at $t_0$. Finally $F_n(iy)\log y$ has a limit different from $0$ for $y\to0$ by
\eqref{eq:F}. So \eqref{eq:growth} shows that a pole of $R$ at $0$ is simple, and $R\ge0$ on $(-\infty,0)$ shows that its
residue is negative. As $R$ tends to $1$ at infinity, this proves \eqref{eq:R}.

\emph{Step 2.} We cancel the common zeros of $P$ and $Q$. Let $p_1<\dots<p_k$ be the zeros of $P$ that remain, and
$c_1\le\dots\le c_k$ those of $Q$, if they are real. Then \eqref{eq:R} is equivalent to
\begin{equation}\label{eq:strict}
  0\le c_1<p_1<c_2<p_2<\dots<c_k<p_k.
\end{equation}
Indeed, if \eqref{eq:R} holds, then $R$ increases between its poles, so it has exactly one zero between two neighboring poles and
one to the right of the last pole. These are $k$ zeros, hence all. If \eqref{eq:strict} holds, then the residue of $R$ at $c_i$ is
$\prod_j(c_i-p_j)/\prod_{j\ne i}(c_i-c_j)$, which has $k-i+1$ negative factors in the numerator and $k-i$ in the denominator.

Let $\delta(x)$ be the number of zeros of $Q$ in $(-\infty,x]$ minus the number of zeros of $P$ in $(-\infty,x]$, with
multiplicities. This function is the same before and after the cancellation, and \eqref{eq:strict} says that all zeros of $Q$ are
real and not negative and that $\delta$ has only the values $0$ and $1$. As the zeros of $P$ are $0,2,3,\dots,n$, this is the
condition of the theorem on the zeros of $Q$ before the cancellation. This proves (a).

\emph{Step 3.} Let $f_Q$ be a Bernstein function. Then $R=f_Q/F_n$ is not negative and has no poles on $(0,\infty)$. The zeros
$2,3,\dots,n$ of $P$ are simple. So they are zeros of $Q$, because otherwise $R$ would change its sign. Hence
$Q(z)=(z-c)(z-2)\cdots(z-n)$ with a real number $c$ and $R(z)=z/(z-c)$, and $c\le0$ because $R$ has no pole on $(0,\infty)$. Suppose
that $c<0$. Then $f_Q(x)/x=F_n(x)/(x-c)\to0$ for $x\to0$. But $f_Q$ is concave and not negative, so $f_Q(x)/x$ does not increase.
It follows that $f_Q=0$, a contradiction. So $c=0$. Conversely, $F_n$ is a Bernstein function by Theorem~\ref{thm:main}. This
proves (b).\qed

\section{Programs and a question}\label{sec:programs}

Two programs in Python accompany the paper. The proofs do not depend on them. The first one, \file{verify.py}, tests
Theorem~\ref{thm:formula} at integers $z$, where both sides are rational combinations of logarithms of integers, and the algebra
of Theorem~\ref{thm:all} in exact arithmetic, and it computes the integral of Theorem~\ref{thm:main} for $n\le4$ numerically.
The second one, \file{second\_check.py}, shares no code with it. It computes $\log G_n$ from \eqref{eq:def} alone and looks for
negative imaginary parts of $f_Q$ in $\HH$ for $n\le6$.

For $n=1$ Pedersen \cite{Pe2} replaced the zeros $-1,-2,\dots$ of $1/\Gamma(z+1)$ by other negative numbers and found a condition
under which one still gets a Pick function.

\emph{Question.} Let $n\ge2$, and let $N(t)$ be the number of elements $\le t$ of a sequence of positive numbers. Suppose that
$N(t)/t^n$ is bounded and that the integral converges. When is
\[
  \frac{z-1}{\Log z}\int_0^\infty\frac{N(t)}{t(t+1)\cdots(t+n)}\,\frac{dt}{t+z}
\]
a Pick function?

\section*{Acknowledgments}

The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.


\begin{thebibliography}{9}
\raggedright

\bibitem{BP1} C. Berg and H. L. Pedersen, A completely monotone function related to the gamma function, J. Comput. Appl. Math.
\href{https://doi.org/10.1016/S0377-0427(00)00644-0}{133 (2001), 219-230}.

\bibitem{BP2} C. Berg and H. L. Pedersen, Pick functions related to the gamma function, Rocky Mountain J. Math.
\href{https://doi.org/10.1216/rmjm/1030539684}{32 (2002), 507-525}.

\bibitem{BP3} C. Berg and H. L. Pedersen, A one-parameter family of Pick functions defined by the gamma function and related to the
volume of the unit ball in $n$-space, Proc. Amer. Math. Soc. 139 (2011), 2121-2132,
\href{https://arxiv.org/abs/0912.2185}{arXiv:0912.2185}.

\bibitem{DPS} S. Das, H. L. Pedersen and A. Swaminathan, Pick functions related to the triple gamma function, J. Math. Anal. Appl.
\href{https://doi.org/10.1016/j.jmaa.2017.05.080}{455 (2017), 1124-1138}.

\bibitem{DS} S. Das and A. Swaminathan, Pick functions related to the multiple gamma functions of order $n$, preprint, 2016,
\href{https://arxiv.org/abs/1601.03167v1}{arXiv:1601.03167v1}.

\bibitem{Pe1} H. L. Pedersen, The double gamma function and related Pick functions, J. Comput. Appl. Math.
\href{https://doi.org/10.1016/S0377-0427(02)00604-0}{153 (2003), 361-369}.

\bibitem{Pe2} H. L. Pedersen, Pick functions related to entire functions having negative zeros, Electron. Trans. Numer. Anal.
\href{https://etna.ricam.oeaw.ac.at/vol.27.2007/pp94-112.dir/pp94-112.pdf}{27 (2007), 94-112}.

\bibitem{Vi} M.-F. Vign\'eras, L'\'equation fonctionnelle de la fonction z\^eta de Selberg du groupe modulaire
$\mathrm{PSL}(2,\mathbb Z)$, Ast\'erisque 61 (1979), 235-249.

\end{thebibliography}
\end{document}